\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}

\hypersetup{
  pdftitle={Lehmer-Type Height Bounds Extend to Frobenius-Type Rational Maps over the Field of All Periodic Points},
  pdfauthor={Dave Goel}
}

\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}

\newcommand{\stmtname}{}
\theoremstyle{plain}
\newtheorem*{stmtplain}{\stmtname}
\newenvironment{stmt}[2][]{\renewcommand{\stmtname}{#2}\if\relax\detokenize{#1}\relax\begin{stmtplain}\else\begin{stmtplain}[{#1}]\fi}{\end{stmtplain}}

\title[Lehmer-type height bounds over periodic point fields]{Lehmer-Type Height Bounds Extend to Frobenius-Type Rational Maps over the Field of All Periodic Points}
\author{Dave Goel}

\usepackage{xurl}
\dimen\footins=9.2in
\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize \href{https://doi.org/10.5281/zenodo.25325083}{December 17, 2026}\textsuperscript{\normalfont 1} \textperiodcentered{} \href{https://mathpreprints.org/ORDZK.KZVPW}{mathpreprints.org/ORDZK.KZVPW}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Let \(f_1,\ldots,f_n\) be rational maps over a number field \(K\) of the same degree at least two, all with good, purely inseparable reduction at one finite place. Let \(F\) be the field generated over \(K\) by all their periodic points. For every wandering point \(x\) of any one of the maps we prove a canonical height bound \((c/D)\exp(-C\sqrt{\log(2D)})\), where \(D=[F(x):F]\). This extends the relative Lehmer phenomenon for power maps, where sharper logarithmic losses are known, to rational maps under this reduction hypothesis. It includes Latt\`es maps satisfying the hypothesis and allows periodic critical points and ramification of \(K\).

We obtain the same bound for the essential minimum of every irreducible nonpreperiodic subvariety of \((\mathbb P^1)^n\) for the split map, with \(D=D_V\) the geometric degree times the degree of definition over \(F\). The constants are independent of the subvariety. Even for hypersurfaces the exponent one of \(D_V\) cannot be lowered. For a monic integral polynomial with this reduction we deduce a lower bound \(c\exp(-C\sqrt{\log(2D)})\) for every positive dynamical Mahler measure of an integral polynomial of degree \(D\) in \(n\) variables.

We compare the conjugates of different iterates using a central Frobenius action on periodic points. Local clusters control losses when the relative degree drops. To pass from points to arbitrary dimension we intersect with periodic coordinate divisors and bound the tails of preperiodic points of bounded relative degree.\footnotemark[2]
\end{abstract}
{\renewcommand{\footnotesize}{\fontsize{5.6}{6.4}\selectfont}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_dynamical-lehmer-periodic-fields/tree/main/timestamps}{timestamp proofs} on GitHub):
\leftmargini=2\labelsep\begin{itemize}\raggedright
\item \textbf{2026-12-17, 21:59 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25325083}{doi:10.5281/zenodo.25325083} (latest \href{https://doi.org/10.5281/zenodo.25325082}{25325082}) $\cdot$ \href{https://github.com/david44hello/paper_dynamical-lehmer-periodic-fields/tree/v1}{GitHub v1} $\cdot$ \href{https://hexagonmath.org/2612.04569}{Hexagon 2612.04569}
\item \textbf{2026-12-23, 16:30 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25572780}{doi:10.5281/zenodo.25572780} $\cdot$ \href{https://github.com/david44hello/paper_dynamical-lehmer-periodic-fields/tree/v2}{GitHub v2}
\end{itemize}}
\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_dynamical-lehmer-periodic-fields/tree/v1/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32). 14 of 32 checked statements are proved unconditionally (the residue-map, common-iterate, normalization, ultrametric, and contact-inequality display~6 steps of~Sections~2.1 and~2.2, the affine-grid count of~Section~6.3, and the univariate coefficient, iterate-choice, factorial-exponent, power-sum, and subpower-absorption steps of~Section~7), and 18 (the contact-iteration display~7, fixed-depth, and periodic-tail display~8 steps of~Section~2.3, the exceptional, collision-cluster, cluster-contact, cluster-sum, drop display~10, and level-contact steps of~Sections~4 and~5 and the deduction of display~1 for~Theorem~A, the fibre-sum display~14, slice-recursion, and limit steps of~Section~6 and the final step of~Theorem~B, and the cut-degree display~17, degree-sum, content, and final steps of~Section~7 and~Theorem~D) are proved from their stated hypotheses representing unformalized steps of this paper and cited inputs (initial contact bounds, local fibre separation and injectivity outside exceptional residue cycles, averaged height and energy inequalities, cluster-size bounds, pointwise height bounds and slice recurrences, Zhang's inequality display~13, geometric degree bounds, height and Mahler-measure comparisons display~19, and primitive-part nonnegativity), passed as theorem inputs (not formalized in Lean, and not custom Lean axioms). Theorems~A--D as stated, verification of the above hypotheses for the paper's rational maps and subvarieties, and the canonical heights, adelic metrics, and arithmetic intersection theory behind displays~9, 13, and~19 are not formalized as stated.}
}
\setcounter{footnote}{2}

\newpage
\setcounter{tocdepth}{1}
\tableofcontents

\section{Statements}

\begin{itemize}
\tightlist
\item
  Extending the classical multiplicative setting to rational maps with the stated reduction, we bound the canonical height of a wandering point in terms of its degree over the field of \emph{all periodic points} of the given maps. Even for a point rational over this infinite field we get a positive gap.
\item
  We prove the corresponding lower bound for the essential minimum of any nonpreperiodic subvariety. We also give a polynomial bound for the total degree of its maximal preperiodic subvarieties and a threshold below which all points lie on them.
\item
  For a monic polynomial over the integers in our class we obtain a degree bound for positive dynamical Mahler measure in any fixed number of variables.
\end{itemize}

\subsection{The setting}

Let \(K\) be a number field, \(v\) a finite place over \(p\), and \(f_i:\mathbb P^1\to\mathbb P^1\), \(1\le i\le n\), morphisms over \(K\) of the same degree \(d_0>1\), given by rational functions. Assume good reduction at \(v\) with purely inseparable reduction for each map. This means that in good coordinates defined over \(K_v\) the residue maps induce purely inseparable extensions of rational function fields. Fixed changes of coordinates over \(K\) are harmless, and coordinates giving good reduction over \(K_v\) may be approximated over \(K\) by openness and preservation of the reduced map for sufficiently close choices. We do not change the given polynomial coordinates in the Mahler application.

Write \(\Psi=(f_1,\ldots,f_n)\) on \(X=(\mathbb P^1)^n\), and set
\[
F=K\big(\,\bigcup_i\mathrm{Per}(f_i)\,\big),\qquad
L=\mathcal O(1,\ldots,1),\qquad
h_\Psi(x)=\sum_i\widehat h_{f_i}(x_i).
\]
Here periodic means fixed by some positive iterate, preperiodic means having finite forward orbit, and wandering means not preperiodic. These terms apply also to irreducible closed subvarieties using their reduced images. Heights are absolute and logarithmic, with \(\widehat h_f(x)=\lim_j(\deg f)^{-j}h(f^j x)\) for ordinary projective height \(h\). This is the canonical height of Call--Silverman \cite{CS93}. It differs from \(h\) by a bounded amount and satisfies the multiplication law under iteration. These facts follow by telescoping \(h(fx)=(\deg f)h(x)+O_f(1)\). It vanishes exactly on preperiodic points by Northcott since every orbit lies in a fixed number field.

For a geometric irreducible closed subvariety \(V\) put
\[
\delta=\deg_L V,\qquad b_V=[F(V):F],\qquad D_V=b_V\delta .
\]
The degree of definition \(b_V\) is the number of conjugate subvarieties under \(\mathrm{Gal}(\bar K/F)\), equivalently the degree of the minimal field of definition over \(F\) by descent or Chow coordinates. Write \(\mu(V)\) for the infimum of \(t\) such that \(V(\bar K)\) of height \(h_\Psi\le t\) is Zariski dense. Throughout, positive constants \(c,C\) may change, depending only on the fixed field, place and maps, including the number of factors. Write \(B_C(D)=\exp(C\sqrt{\log(2D)})\) for \(D\ge1\).

\begin{stmt}{Theorem A}
For every \(i\) and every wandering \(x\in\mathbb P^1(\bar K)\),
\[
\widehat h_{f_i}(x)\ge\frac{c}{D B_C(D)},
\qquad D=[F(x):F]. \tag{1}
\]
\end{stmt}

\begin{stmt}{Theorem B}
For every nonpreperiodic \(V\),
\[
\mu(V)\ge \frac{c}{D_V B_C(D_V)} . \tag{2}
\]
In particular a subvariety with a dense set of preperiodic points is preperiodic. Conversely every preperiodic subvariety has dense preperiodic points.
\end{stmt}

\begin{stmt}[{covering small points}]{Theorem C}
For every irreducible \(V\) put \(r=\dim V\) and \(a_r=(r+3)!/6\). There are finitely many maximal irreducible preperiodic subvarieties \(Y\subseteq V\), including points. We have
\[
\sum_Y\deg_L Y\le C D_V^{a_r} B_C(D_V),\qquad
\{x\in V(\bar K): h_\Psi(x)\le c D_V^{-a_r}/B_C(D_V)\}
\subseteq \bigcup_Y Y . \tag{3}
\]
\end{stmt}

\begin{stmt}{Theorem D}
Let the map in each coordinate be a monic \(f\in\mathbb Z[z]\) of degree greater than one satisfying our reduction hypothesis in polynomial coordinates. For \(P\in\mathbb Z[X_1,\ldots,X_n]\) of total degree \(D\ge1\) and equilibrium probability measure \(\nu_f\) on the complex Julia set, put \(m_f(P)=\int\log|P|\,d\nu_f^{\otimes n}\). Then
\[
m_f(P)>0\quad\Longrightarrow\quad
m_f(P)\ge c/B_C(D). \tag{4}
\]
The constants \(c,C\) here depend only on \(f,n\), since we may fix one admissible rational prime for \(f\). For example any \(z^{p^j}+c\) with \(j\ge1\) and \(c\in\mathbb Z\) is allowed.
\end{stmt}

The exponent one in (1) is necessary. Take an inverse image under the \(j\)th iterate of a fixed wandering \(K\)-point, which exists by unbounded height. Its height is a fixed positive constant times \(d_0^{-j}\) while its relative degree is at most \(d_0^j\). The product of that point with the other projective lines gives the same test for (2) on hypersurfaces, since the remaining coordinates have dense periodic points. Here the degree tested is \(D_V\), including the field factor. We do not remove the subpower loss.

\subsection{Background and method}

\textbf{Classical cases.} For \(f(z)=z^{p^k}\) the finite nonzero periodic points are precisely the roots of unity of order prime to \(p\). For \(z^2\) over \(\mathbb Q\) the field is \(\mathbb Q(\mu_{\mathrm{odd}})\subset\mathbb Q^{\mathrm{ab}}\). In the power-map case (1) and (2) are known with sharper logarithmic losses. For (1) see F. Amoroso and U. Zannier \cite[{Theorem 1.1}]{AZ00}, with factor \((\log\log(5D)/\log(2D))^{13}\). For the gap \((\log 5)/12\) on nontorsion elements of \((\mathbb Q^{\mathrm{ab}})^\times\) see F. Amoroso and R. Dvornicich \cite{AD00}. For (2) see E. Delsinne \cite[{Corollary 1.7 and Remark 1.8}]{Del09}, and the earlier F. Amoroso and S. David \cite{AD99}. To see the comparison, discard fixed zero or infinity coordinates and use the nonpreperiodic hypersurface projection of \S{}7.2, also allowing a point on one line. Its torus part lies in no proper algebraic subgroup, since a hypersurface contained in one would be a torsion coset. Its obstruction index over \(K^{\mathrm{ab}}\) is at most \(D_V\) by taking conjugates of its affine equation, since \(F\subset K^{\mathrm{ab}}\). Projection cannot increase the sum height, which dominates the standard torus height. Compare (3) with F. Amoroso and E. Viada \cite{AV09} on small points and cosets. In (4) the power map gives ordinary Mahler measure, with precedents in Dobrowolski's theorem \cite{Dob79} and Amoroso--Zannier \cite[{Corollary 1.2}]{AZ00}.

The normalized Chebyshev map \(T_p(u+u^{-1})=u^p+u^{-p}\) reduces to \(z^p\) and is covered by the same multiplicative comparison. By iteration \(\widehat h_{T_p}(u+u^{-1})=2h(u)\). Its periodic points lift to roots of unity away from infinity. For the coordinatewise quotient, the preimage has degree at most \(2^n\) times the original degree by the projection formula. A component has field degree over \(K^{\mathrm{ab}}\) at most \(2^n b_V\) by the bound on the number of components and the cyclotomic description of the periodic points. A preperiodic component would have preperiodic image. See L. Pottmeyer \cite[{Propositions 5.1--5.2}]{Pot13} for the height relation and the gap over \(K^{\mathrm{ab}}\). Our concern is the joint periodic field for general split systems with Frobenius-type reduction. We use central Frobenius on this field in place of any abelianity assumption or appeal to class field theory.

For the dynamical Lehmer conjecture see J. H. Silverman \cite[{Conjecture 3.25}]{Sil07}. Theorem A gives the exponent up to the displayed subpower loss also for the degree over \(K\), since \([F(x):F]\le [K(x):K]\). J. Mello \cite[{Theorem E}]{Mel26} gives the factor in (1) for the degree \([K(x):K]\ge2\) for monic integral polynomials of Frobenius shape. We credit in particular his separation of a stretch of constant degrees from degree drops, and his use of ramified clusters and superattracting cycles. Compare also J. W. Yap \cite{Yap26}, \S{}5 on counting conjugates at two levels and \S{}6 on tower length, for the one-place elliptic method, and M. Baker \cite{Bak06}, Theorem 1.1 and the discussion after Corollary 2.3, for the energy method and its determinant proof. We give the local and global estimates used here in full. The periodic field supplies a common action of Frobenius that permits a comparison between entire relative orbits. Projective distances handle poles, and the derivative test uses only one finite exceptional set of residue classes.

For the qualitative problem see S. Zhang \cite[{\S{}2}]{Zha95} and D. Ghioca, K. D. Nguyen and H. Ye \cite[{Theorem 1.1}]{GNY18} for nonexceptional maps. Their Proposition 2.1 gives the qualitative projection reduction underlying \S{}7.2. J. Xie \cite[{Theorem 1.1}]{Xie18} proves that an irreducible subvariety of \(\mathbb P^N_{\mathbb C_p}\) with a dense set of periodic points of a lift of Frobenius is periodic. His Corollary A.2(i) treats polarized lifts more generally. Here the common reduction hypothesis permits exceptional maps as well. Our quantitative result depends on this fixed system. It controls the dependence on the subvariety, even when defined far up the periodic field.

For comparison with (3) see N. M. Mavraki and J. W. Yap \cite[{Theorem 1.1}]{MY25}. We give a separate calculation for a hypersurface image using its equation and a multiplication matrix. A. Carter, M. Lal\'{\i}n, M. Manes, A. B. Miller and L. Mocz \cite[{Definition 1.1 and Proposition 3.2}]{CLMMM22} define the dynamical Mahler integral and prove convergence and nonnegativity for integral polynomials. See also the survey by the first four authors \cite{CLMM24}, \S{}6.2 on the connection with heights. Equation (19) answers the height question following their Definition 1.1 on p.~5 for primitive integral polynomials, specifying the normalization and multiplicities. Our lower bound (4) depends on the degree. Their Conjecture 1.4 asks for a uniform positive gap in one variable.

We use the logarithmic integral without dividing by degree. These comparisons with Mello, Yap and Mavraki--Yap are for credit and context only. We use no unpublished result. For works also available in author versions, numbering in the citations to Baker, Ghioca--Nguyen--Ye, Fakhruddin, the five-author paper and the four-author survey refers respectively to arXiv:math/0507484v4, arXiv:1705.04873v1, arXiv:math/0212208v1, arXiv:2110.06496v2 and arXiv:2204.04101v1.

\section{Periodic lifts and preperiodic tails}

\subsection{A common iterate}

Let \(q\) be the cardinality of the residue field of \(K_v\) and let \(e_0=e(K_v/\mathbb Q_p)\). Write \(w(p)=1\) at a prolongation. A purely inseparable rational function of degree \(d_0\) over this finite field is a linear fractional transformation of \(z^{d_0}\), with \(d_0\) a power of \(p\). Indeed factor off powers of \(p\) until the remaining map is separable, hence of degree one. First take an iterate making \(d_0\) to that power an integral power of \(q\). The corresponding powering now commutes with every linear fractional transformation over the residue field. Taking a further common iterate killing the finitely many linear fractional parts, we obtain maps
\[
g_i=f_i^{\,a},\quad d=d_0^a=q^b,\qquad
\bar g_i(z)=z^d. \tag{5}
\]
Superscripts on maps denote iteration. Passing to these iterates preserves periodic points, preperiodicity of subvarieties and canonical heights. Write \(G\) for the split map with components \(g_i\), and \(g\) for any one of them. Choose a pair of homogeneous lifts over \(K\) integral at \(v\) with reduction \((X^d,Y^d)\), by scalar normalization.

For distinct points of \(\mathbb P^1(\bar K_v)\) define \(i_w(x,y)\) by the valuation of the wedge of homogeneous representatives normalized at \(w\) to have maximum absolute coordinate one. Set \(i_w(x,x)=+\infty\). It is nonnegative, positive precisely for equal reductions, and the contact of two points is at least the smaller of their contacts with any third point, by a common affine chart in a residue class. Good reduction preserves unit normalization of representatives. For \(s=i_w(x,y)>0\),
\[
i_w(gx,gy)\ge \min(ds,s+1/e_0). \tag{6}
\]
Indeed subtract the \(d\)th power of the input wedge from the wedge of the lifted images. All coefficients of the difference are divisible by a uniformizer by (5). The quotient vanishes on proportional pairs and is divisible by the input wedge over the integer ring by primitivity. Evaluation proves (6).

\subsection{The periodic field}

For the reduction bijection see Xie \cite[{p. 1735}]{Xie18}. The description of periodic points by a Frobenius equation is due to Medvedev and Scanlon (Lemma 4.9 in \cite[{pp. 1739--1740}]{Xie18}). Here we need the same action on the joint periodic field at every prolongation of \(v\).

The \(d\)-power map permutes the algebraic residue points in finite cycles. For each such point \(u\) there is a unique periodic lift \(\eta_u\) for \(g\) in its residue disc. In fact if \(u\) is fixed by the \(j\)th iterate, the fixed-point equation reduces to the separable equation \(z^{d^j}=z\), using the reciprocal chart at infinity. Hensel lifting over a finite unramified extension gives a unique solution in that disc. Taking a common multiple of two possible periods gives uniqueness across periods. Thus \(g\eta_u=\eta_{u^d}\). These lifts are algebraic over the number field because they satisfy the fixed-point equations. There are exactly \(d^j+1\) distinct fixed points of \(g^j\), all simple.

The periodic sets are stable under absolute Galois over \(K\). It follows that \(F/K\) is Galois and unramified above \(v\), meaning that every finite subextension is unramified there. At every prolongation the \(b\)th power of a lift of arithmetic Frobenius acts on each periodic point of each \(g_i\) by \(g_i\), by reduction and uniqueness. Consequently these elements restrict to one and the same \(\Phi\) on \(F\). For every \(\tau\in\mathrm{Gal}(F/K)\) the conjugate \(\tau\Phi\tau^{-1}\) also acts by \(g_i\) on each \(\mathrm{Per}(g_i)\), since \(g_i\) is defined over \(K\). These points generate \(F\), proving centrality. No such commutation in the absolute Galois group is asserted. In particular if \(O\) is a full orbit over \(F\), then \(\Phi^{-j}O\) is well-defined using any lift, simultaneously at all prolongations.

\subsection{Uniform local bounds}

If \(z\) of reduction \(u\) has inertia orbit of size at most \(m\), then
\[
\begin{aligned}
s_0&=\frac{1}{e_0(d-1)},\qquad j_0=\lceil\log_d m\rceil,\\
i_w(g^j z,\eta_{u^{d^j}})&\ge
\begin{cases}
\min\left(d^j/(e_0m),s_0\right) & (0\le j<j_0),\\
s_0+(j-j_0)/e_0 & (j\ge j_0).
\end{cases}
\end{aligned} \tag{7}
\]
Indeed the inertia orbit size equals the relative ramification index of the point field, by taking a finite Galois closure and intersecting the point stabilizer with inertia. Adjoining an unramified periodic lift leaves this index unchanged. Thus the initial contact is at least \(1/(e_0m)\). Use (6), which multiplies the lower bound by \(d\) up to \(s_0\) and adds at least \(1/e_0\) per step thereafter. For \(m=1\) we have \(j_0=0\) and the initial contact already exceeds or equals \(s_0\). At \(j_0\) the contact is at least \(s_0\) since \(d^{j_0}/(e_0m)\ge 1/e_0\ge s_0\). In particular after \(\lceil\log_d m\rceil+O(1)\) steps we reach any prescribed fixed depth. If the point is defined over an extension of \(F\) of degree at most \(m\) this argument applies, since absolute local inertia fixes \(F\).

There is a fixed finite union \(\mathcal B\) of residue cycles and a fixed \(s_1>s_0\) with the following properties for every \(u\).

\begin{itemize}
\tightlist
\item
  If \(u\notin\mathcal B\), \(g\) is injective at depth at least \(s_1\) about \(\eta_u\).
\item
  At depth at least \(s_1\) about \(\eta_u\), the only preimage of \(g\eta_u\) is \(\eta_u\), even for \(u\in\mathcal B\).
\end{itemize}

Write \(g=A/B\) in the affine chart of (5), so \(B\) is a unit on finite residue discs. The polynomial \(A'B-AB'\) is nonzero in characteristic zero. Divide it by a coefficient of largest absolute value and exclude the residual roots, infinity, and their entire finite cycles. Elsewhere the derivative has a fixed finite valuation. In the Taylor series at each such lift the coefficients are integral. For two distinct arguments at depth exceeding this fixed valuation, the divided difference has a strictly dominant linear contribution. This proves injectivity. For the finitely many excluded lifts the second assertion follows by increasing the depth to separate the finitely many other roots of each fibre. In particular no simplicity of the fibre at a periodic critical point is needed. Use the union and maximum for the finitely many maps.

A preperiodic point of degree at most \(m\) over \(F\) is therefore periodic after at most
\[
\lceil\log_d m\rceil+C \tag{8}
\]
steps. Once it reaches depth \(s_1\) the bound persists. At a later periodic iterate it equals the unique lift, and the second property permits stepping back to the first iterate of the indicated depth. The constants can be taken the same at all prolongations by transporting the data over \(K\).

\section{An energy bound for a finite set}

Fix \(g\) as in \S{}2. For any \(N\ge2\) distinct points \(Z\) of \(\mathbb P^1(\bar K)\) with \(\widehat h_g\le H\),
\[
\frac1N\,\mathbf E_{w\mid v}
\sum_{\substack{x,y\in Z\\x\ne y}}i_w(x,y)
\le C\big(\log(2N)+NH\big). \tag{9}
\]
The expectation is conditional on \(v\) with local degree weights, or equivalently Haar probability on conjugators transporting one prolongation. We count ordered pairs. The points need not form a Galois-stable set. We give the determinant proof to specify the precision and the independence from absolute field degree.

Endow \(\mathcal O(1)\) with its canonical adelic metric for the chosen lift \(g^*\mathcal O(1)\simeq\mathcal O(d)\). Recall Zhang \cite[{Theorem 2.2}]{Zha95}. Starting with the usual maximum metric, iterate taking the \(d\)th root of pullback. The sup norm of log ratios contracts by \(1/d\) and the first difference is bounded by compactness on the projective analytic space. At every good integral lift, in particular at \(v\), the initial metric is fixed by preservation of unit representatives. Only finitely many places require a change. The limit has isometric pullback, and its height is \(\widehat h_g\) by taking the limit on points. At archimedean places one can equally start with a smooth semipositive metric. These metrics are semipositive as limits of semipositive metrics.

In degree \(k\) choose a basis of the homogeneous forms with log sup norms at each place \(u\) of \(K\) at most \(C_u\log(2k)\) for constants zero outside a fixed finite set. Here is a construction for \(k\ge1\). The two degree \(d\) lift polynomials have no common projective zero. Their ideal in \(K[X,Y]\) contains all forms of sufficiently high degree by the homogeneous Nullstellensatz. Consequently the ring is spanned over the subring they generate by finitely many fixed low degree monomials, by induction on degree. Every degree \(k\) form is a linear combination of products of one of these generators and a pullback of degree at most \(k/d\) before pullback. Repeat until degree zero and select a basis from the resulting products. Each product has \(O(\log(2k))\) factors, iterated pullbacks of fixed monomials, giving the asserted bound by isometry. Every selected form has integral coefficients at \(v\) by substitution.

Take \(k=N-1\). The evaluation determinant at \(Z\) is nonzero, as is seen by the homogeneous Vandermonde formula. It lies in the tensor product of the degree \(k\) fibres at the points. Compute its norms in any common finite field of definition. Their weighted log sum is \(-k\sum_{x\in Z}\widehat h_g(x)\) by the product formula in arbitrary algebraic frames. The basis bound, the ultrametric inequality and the factor \(N!\) at infinity give an upper estimate \(C N\log(2N)\) before using \(v\). At \(w\mid v\) use unit representatives. The change from monomials has integral determinant. We need only this one-sided estimate at \(v\), so no exact resultant formula for the determinant as in Baker \cite[{Proposition 2.6}]{Bak06} is required and \(N\) need not belong to his set \(\Sigma\). The remaining Vandermonde determinant is the product of pairwise wedges, giving the upper bound \(-(\log p)\sum_{x\ne y}i_w(x,y)/2\) on the log norm. The absolute weight of this place of \(K\) is \([K_v:\mathbb Q_p]/[K:\mathbb Q]\). Combining and dividing by \(N\) proves (9).

\section{When the relative degree drops}

Fix a wandering point \(x\), put \(h_0=\widehat h_g(x)\), and let \(O\) denote its full orbit over \(F\) of size \(D\). Set \(O_j=g^j O\) and \(D_j=|O_j|\). Each \(O_j\) is transitive over \(F\) and the map \(O\to O_j\) has constant fibre size \(D/D_j\). These finite sets and all their images are independent of the choice of place. The following dichotomy will be useful. Either \(h_0\ge c/D\), or at \emph{every} \(m\ge0\) with \(D_{m+1}<D_m\) we have
\[
D_m d^m\le C D\log(2D). \tag{10}
\]

\subsection{Concentration at finitely many residues}

At each \(w\) partition \(O\) by reduction. Write \(N_u\) for the size of its class at \(u\) and omit empty classes. Transport the exceptional set \(\mathcal B\) of \S{}2 and its periodic lifts with the place. Suppose
\[
\mathbf E_{w\mid v}\sum_{u\in\mathcal B}N_u
\ge D/2 .
\]
For the fixed map \(g\) take a homogeneous polynomial \(P_*\) over \(K\) whose simple zeros are exactly the \(K\)-conjugates of its own periodic lifts of the residues in \(\mathcal B\). Only the set of exceptional residue cycles is common to the maps. The periodic lifts can differ. Such a form exists by taking the distinct minimal polynomials homogenized and including the factor at infinity if needed. Its degree \(l\) is fixed and all roots are periodic. Its root set contains the appropriate lifts at every prolongation. This construction is used only if the exceptional set is nonempty.

For any \(z\) off these zeros and any \(w\) let
\[
\lambda_w(z)=\log
\frac{\|P_*\|_w\,\|\mathbf z\|_w^l}{|P_*(\mathbf z)|_w},
\]
where the two norms are maximum norms on coefficients and homogeneous coordinates. At finite places this is nonnegative and equals \(\log p\) times the sum of contacts with the roots when \(w\mid v\), by factorization and multiplicativity of the Gauss norm. At infinity it is at least \(-\log(l+1)\). The global weighted sum equals \(h(P_*)+l h(z)\) for projective coefficient and point heights.

By (7) with \(m\) there replaced by \(D\), after \(j=\lceil\log_d D\rceil+C_T\) steps the indicated exceptional rows have contact at least any prescribed \(T\) with a root. Indeed the exceptional set consists of whole cycles. No row ever hits a root since \(x\) is wandering. Average the preceding height identity over the \(D\) original points, evaluating at their \(j\)th images with repetitions. We obtain
\[
h(P_*)+l(d^j h_0+C_g)\ \ge\
\frac{[K_v:\mathbb Q_p]}{2[K:\mathbb Q]}\,T\log p-\log(l+1)
\]
using height comparison with constant \(C_g\) and \(\sum_{w\mid\infty}n_w=1\) for the absolute local weights. Take \(T\) a sufficiently large fixed constant. This proves \(h_0\ge c/D\).

\subsection{The other residue classes}

Assume now the mean number of nonexceptional rows is at least \(D/2\). Suppose \(D_{m+1}<D_m\). Every point of \(O_m\) has a distinct partner there with the same image under \(g\), by transitivity. They reduce to the same point by (5). At each \(w\), the original class at \(u\) maps to precisely
\[
M_u=N_u D_m/D
\]
points of \(O_m\), forming one residue class at \(u^{d^m}\). This uses both constant fibre size and bijectivity of residue iteration. In particular \(M_u\ge2\).

Every original row in this class has inertia orbit of size at most \(N_u\), since inertia fixes \(F\) and preserves reduction. If \(u\notin\mathcal B\) we must have \(d^m\le C_1 N_u\). Otherwise (7) followed by a fixed number of additive steps in (6) puts the entire output class at depth at least \(s_1\) about the corresponding periodic lift, contrary to the partner and injectivity in \S{}2.3. More explicitly, one can take \(C_1=d^{2+\lceil e_0 s_1\rceil}\) by first iterating \(\lceil\log_d N_u\rceil\) times to reach \(s_0\). Thus (7) gives contact at least \(c_1 d^m/N_u\) between each pair in the output class, with \(c_1=\min(1/e_0,s_0/C_1)\). For a fixed output row, summing over all \(M_u-1\) other points in this output class, regardless of their next image, gives at least
\[
(M_u-1)c_1 d^m/N_u\ge c_1 D_m d^m/(2D).
\]
The nonexceptional fraction is unchanged on passing to \(O_m\). Averaging over rows and places and applying (9) to \(O_m\) now yields
\[
D_m d^m/D\le C_2\big(\log(2D_m)+D_m d^m h_0\big).
\]
If \(h_0<1/(2C_2D)\) this proves (10). Otherwise we already have the other alternative. This controls the entire cost of all drops up to and including the last one, without requiring any drop to have the full factor \(d\).

\section{A stretch of constant relative degree}

We finish Theorem A. Use the second alternative of \S{}4. Let \(j=0\) if there is no degree drop, and otherwise let \(j\) be one more than the last index \(m\) of a drop. There are only finitely many drops since the degrees are positive integers. Put \(D'=D_j\) and \(O'=O_j\). By (10),
\[
D' d^j\le C D\log(2D). \tag{11}
\]
For an integer \(t\ge2\) consider the following set of algebraic points, using the action on whole orbits defined in \S{}2.2:
\[
Z=\bigcup_{i=t}^{2t-1} g^i\Phi^{-i}O' .
\]
With any lift \(\widetilde\Phi\), level \(i\) equals \(\widetilde\Phi^{-i}O_{j+i}\). Each level has \(D'\) distinct points by constancy of degree and commutation with \(g\) of all absolute Galois lifts. Distinct levels have different positive heights \(d^{j+i}h_0\). Thus \(N=|Z|=tD'\). Fix a prolongation \(w\) and choose for \(\Phi\) the local Frobenius lift to power \(b\) there. Centrality on \(F\) makes \(Z\) independent of \(w\). Indeed the local lifts at different places all restrict to \(\Phi\) and any discrepancy between lifts acts by a permutation on the full relative orbit. This lets us average (9) for a single set \(Z\).

Consider a residue class of \(O'\) of size \(s\ge1\) at \(u\). It gives \(s\) points at every level in the \emph{same} residue disc at \(u\), since the residue power of \(\Phi\) is the \(d\)-power map. Their contacts with \(\eta_u\) are at least \(c t/s\) uniformly. Indeed the inverse Galois lift preserves local inertia orbit sizes at \(w\), so we can use (7) with \(m=s\) on the transformed points. If \(s\ge d^{t/2}\), multiplying the bound there by \(s\) gives at least \(\min(d^t/e_0,s_0 d^{t/2})\), which dominates \(ct\). If \(s<d^{t/2}\), after at most \(\lceil t/2\rceil\) iterations the contact has reached \(s_0\), and every remaining step adds at least \(1/e_0\). This proves the bound, including \(s=1\).

There are \(ts-1\ge ts/2\) other points in this disc for each row, so the sum of contacts per row is at least \(ct^2/2\) at every prolongation. By (9),
\[
t^2\le C\big(\log(2tD')+tD'd^{j+2t}h_0\big).
\]
Take \(t=\lceil A\sqrt{\log(2D)}\rceil\) with \(A\) a sufficiently large fixed constant. Then the logarithmic term including its constant is at most \(t^2/2\) for every \(D\ge1\), since \(D'\le D\). It follows from (11) that
\[
h_0\ge\frac{ct}{D'd^j d^{2t}}
\ge \frac{c' t}{D\log(2D)\,d^{2t}} .
\]
This implies (1) after increasing \(C\) in \(B_C\). The only properties used of the relative base were that it is Galois, unramified above \(v\), and admits one common Frobenius power central in its Galois group with residue action as in (5). In particular the relative degree can equal one.

\section{Periodic slices and the essential minimum}

\subsection{Heights on the product}

Let \(\bar L_i\) denote the pullback from coordinate \(i\) of the metrized line of \S{}3 for \(g_i\), and write \(\bar L=\sum_i\bar L_i\) in additive notation. Use the height
\[
H(V)=(\bar L^{r+1}\mid V),\qquad r=\dim V,
\]
with normalized absolute place weights, without dividing by the geometric degree or by \(r+1\). All intersections can be taken over a number field of definition of the cycles and sections involved at that step. They are unchanged by further finite extension. No arithmetic intersection is taken over the infinite field \(F\).

We recall the properties we need. For a list \(\bar A_1,\ldots,\bar A_l\) of semipositive metrized lines and an effective \(l\)-cycle \(Z\), write \((\bar A_1\cdots\bar A_l\mid Z)_w\) for the local measure, of mass \((A_1\cdots A_l\mid Z)\). For a section \(s\) of a metrized line \(\bar M\) not vanishing identically on any component, the height recursion reads
\[
\begin{aligned}
(\bar A_1\cdots\bar A_l\mid Z\cdot\operatorname{div}s)
&=(\bar A_1\cdots\bar A_l\bar M\mid Z)\\
&\quad+\sum_w n_w\int\log\|s\|_w\,d(\bar A_1\cdots\bar A_l\mid Z)_w ,
\end{aligned} \tag{12}
\]
where \(n_w\) is the absolute local weight. We use the projection formula and multilinearity. See J. I. Burgos Gil, P. Philippon and M. Sombra \cite{BPS14}, Theorem 1.4.10, Definitions 1.4.11 and 1.5.9, Proposition 1.5.10, Theorem 1.5.11 and Proposition 1.5.14. In this application the metrics are canonical, semipositive and given by models off finitely many places. In (12) we take \(\bar M\) semipositive (more generally integrable), with the logarithm integrable for the displayed measure by the local height theorem. One may choose the other sections generically to meet all cycles properly.

Every mixed height with these \(\bar L_i\) is nonnegative on effective cycles. Indeed approximate them simultaneously by \((G^m)^*\) of the standard projective maximum metrics on the factors divided by \(d^m\). By projection formula it suffices for these approximations to have nonnegative standard mixed heights on the image cycles. On each component use a nonvanishing coordinate section of the last factor in the sense of being nonzero generically. It has sup norm at most one, so (12) reduces the assertion inductively to nonnegative point heights. Pass to the limit by continuity of adelic intersections (Zhang \cite[{Theorem 1.4}]{Zha95}). The same argument allows \(\bar L\) as a factor by expansion. The geometric degree \(\delta\) uses the Segre embedding.

Zhang's successive minima inequality \cite[{Theorem 1.10 and \S{}2}]{Zha95} gives
\[
\delta\mu(V)\le H(V)\le (r+1)\delta\mu(V). \tag{13}
\]
To use the formulation over \(\mathbb Q\), view \(V\) over a number field of definition as a \(\mathbb Q\)-scheme by composition. Its geometric components after this change are the conjugates indexed by embeddings, with the same successive minima. The degree and unnormalized intersection height both acquire the field-degree factor, which cancels. Here the height of a point for \(\bar L\) is \(h_\Psi\), and all successive minima are nonnegative. For the ampleness convention in that inequality, apply Zhang \cite[{(2.3)}]{Zha95} to the polarized product and restrict its ample metrized line to \(V\). The product metric has the required isometry and agrees with the canonical one by uniqueness in Zhang \cite[{(2.2)}]{Zha95}. The height \(H(V)/\delta\) scales by \(d\) under \(G\) by the projection formula and the isometry, so preperiodicity implies \(H(V)=0\).

\subsection{Excluding low-degree preperiodic points from general fibres}

Suppose \(V\) is not preperiodic. For each fixed \(M\) the set of preperiodic points of \(V\) of degree at most \(M\) over \(F\) is not dense. Otherwise (8) in every coordinate gives a single iterate \(V'=G^j V\) with dense periodic points. We recall Scanlon's conjugation argument in Xie \cite[{pp. 1739--1740}]{Xie18} (see also Corollary A.2(i) there). At these points \(G\) agrees with the same lift of \(\Phi\) by \S{}2.2. Both maps take a dense subset to a dense subset of the corresponding image, so \(G V'=\widetilde\Phi V'\) for that lift \(\widetilde\Phi\). Since \(G\) commutes with the lift and the subvariety has only finitely many conjugates over \(K\), \(V'\) is periodic, a contradiction.

For \(r=0\), one coordinate of the point is wandering, so (1) gives (2). For \(r\ge1\) choose \(r\) coordinates giving a dominant generically finite projection
\[
\pi:V\longrightarrow(\mathbb P^1)^r
\]
of degree \(s\ge1\). Such a choice exists by choosing a transcendence basis from the nonconstant coordinates. Reorder them to come first. We have \(s=(L_1\cdots L_r\mid V)\le\delta\). On a nonempty open \(U\) of the base, the map is finite \'etale of degree \(s\), by separability and properness. Remove also the image of the closure of the set just excluded with \(M=b_Vs\). This is still a nonempty open by the dimension bound.

For any periodic tuple in \(U\) all \(s\) points of the fibre are defined individually over extensions of \(F\) of degree at most \(b_Vs\). Indeed the tuple is rational over \(F\) and the fibre has size \(s\) over \(F(V)\). None of the points is preperiodic. Summing (1) on one wandering coordinate of each gives a lower bound on the sum of their heights of
\[
\frac{c}{b_V B_C(b_Vs)} . \tag{14}
\]

\subsection{Averaging the slices}

For each of the \(r\) coordinates take the section given by the diagonal equation on the pair \((g_i^m,\mathrm{id})\). It is a section of \((d^m+1)L_i\) vanishing on the \(d^m+1\) distinct fixed points in that coordinate, by \S{}\S{}2.1--2.2. With the canonical metrics its log sup norms are bounded above by constants independent of \(m\), zero as upper bounds away from finitely many places. Indeed the section is the pullback of the fixed diagonal section under the indicated pair, and the identifications on the metrized lines can be made isometrically by iterating the selected isomorphism. Put \(l=d^m+1\).

Starting with \(Z_0=V\), intersect successively in these coordinates, retaining at step \(j\) the components meeting \(\pi^{-1}U\) with multiplicities, and call their cycle \(Z_j\). The intersection with the next section is proper on every retained component. Over \(U\) the previous fibre conditions cut out part of a union of coordinate slices, each of dimension \(r-j\), and the finite \'etale map ensures that every component there dominates its slice. Thus the next coordinate varies on every such component for \(j<r\). Discarded components cannot meet the desired open set at any later step.

Set \(H_j=(\bar L\bar L_{j+1}\cdots\bar L_r\mid Z_j)\). By (12) and nonnegativity of the discarded heights,
\[
H_j\le l H_{j-1}+C\deg_L Z_{j-1},\qquad
\deg_L Z_j\le l\deg_L Z_{j-1}.
\]
Indeed each geometric mixed degree used for the error is bounded by the Segre degree by expansion. Hence
\[
l^{-r} H_r \le H_0+O_r(\delta/l)\le H(V)+O_r(\delta/l).
\]
The last inequality uses nonnegativity of all terms of the expansion, which contains \(H_0\). The zero-cycle \(Z_r\) counts all the fibres above the grid points in \(U\), with multiplicity one by \'etaleness and simplicity. At most \(O_U(l^{r-1})\) grid points lie outside \(U\). To see this take any nonzero multihomogeneous equation on the complement and apply the elementary polynomial root bound successively, or remove the points at infinity and induct on the number of affine variables using a nonzero leading coefficient. The implied constant need not be uniform because \(V\) is fixed before \(m\) tends to infinity.

Use (14) and let \(m\) tend to infinity. We get \(H(V)\ge c/(b_V B_C(b_Vs))\). The upper side of (13) proves (2). Finally, periodic points are dense on any periodic irreducible subvariety by N. Fakhruddin \cite[{Theorem 5.1}]{Fak03}, applied to the return map with \(L\) restricted to that subvariety. The pullback minus the original line is ample since \(d>1\). There is also a direct argument here. Project the periodic subvariety to independent coordinates as in \S{}6.2. Periodic tuples are dense in the open of finite nonempty fibres by \S{}2.2. Above each such tuple a power of the return map acts on the finite fibre and thus has a periodic point there. These points project densely, so their closure has the full dimension of the irreducible subvariety. Pulling back a dense periodic set along the finite surjection from a preperiodic subvariety gives dense preperiodic points there. This finishes Theorem B.

\section{From the minimum to a covering}

\subsection{A hypersurface calculation}

Work first in \((\mathbb P^1)^s\) for any subcollection of our maps. For an irreducible hypersurface \(Y\) let \(Q\) be its multihomogeneous equation, of individual degrees \(m_i\) and maximum degree \(m\ge1\). Thus \(\deg_L Y=(s-1)!\sum m_i\). Use \(h(Q)\) for the projective height of its coefficient vector. If a subset \(Z\subset Y\) of points of ordinary sum height at most \(H\) imposes the same equations in box degree \(k=2m\) as \(Y\) itself, then
\[
h(Q)\le C_s m(H+1). \tag{15}
\]
Box degree \(k\) means homogeneous of degree \(k\) in each pair of coordinates.

Indeed put \(N=(k+1)^s\), \(h_*=\prod_i(k-m_i+1)\ge 2^{-s}N\). The vanishing space is exactly the multiples of \(Q\) by polynomials of multidegree \((k-m_i)_i\), by principality in the multihomogeneous ring (or use the divisor exact sequence on the product). Select \(N-h_*\) independent evaluation rows from the indicated points. Their common kernel has Pl\"ucker height at most \(N(kH+\log N)\), by complementary minors, the row height bound and the factorial estimate at infinity. The Pl\"ucker coordinates of the kernel can also be computed by wedging the \(h_*\) monomial multiples of \(Q\).

At a finite place the maximum absolute minor of this latter basis equals the coefficient norm of \(Q\) to power \(h_*\). Scale \(Q\) to Gauss norm one and reduce. Multiplication by a nonzero polynomial over the residue field is injective, so some maximal minor is a unit. At an archimedean embedding dehomogenize every pair in the same chart, which just reindexes the coefficients in the prescribed degrees. Write \(\mathfrak m\) for ordinary logarithmic Mahler measure on the unit torus. The Euclidean norm of the wedge is at least \(\exp(h_*\mathfrak m(Q))\). Indeed order the multiplier monomials by increasing lexicographic order and use Gram--Schmidt. Each residual vector is \(Q R\) with lexicographic leading coefficient of \(R\) equal to one. Its coefficient norm is at least \(\exp(\mathfrak m(Q)+\mathfrak m(R))\) by Parseval and Jensen. Successive univariate Jensen inequalities bound \(M(R)=\exp(\mathfrak m(R))\) below by the absolute value of the lexicographic leading coefficient, so \(M(R)\ge1\). Also
\[
\mathfrak m(Q)\ge \log\max|\operatorname{coeff}(Q)|
-\sum_i m_i\log 2 .
\]
This follows by iterating the univariate coefficient estimate obtained by expanding in roots, taking logs and integrating over the other variables. For the univariate estimate each coefficient is at most \(2^{m_i}\) times the leading absolute coefficient times the product of \(\max(1,|\alpha|)\) over roots. Passing from the Euclidean wedge norm to the largest minor costs at most \(N\log(2)/2\) in the log. Summing gives a lower bound \(h_* h(Q)-C_s m N\) for the kernel height, proving (15).

We also have
\[
\mu(Y)\le h(Q)/m+C \tag{16}
\]
for the sum of the canonical heights, allowing an increase in the fixed constant. If \(Y\) is a zero or infinity coordinate divisor this is immediate. Otherwise specialize all but a coordinate of maximum degree at arbitrary roots of unity in a dense open set where the affine polynomial retains degree \(m\). The log height of its coefficient vector is at most \(h(Q)+(s-1)\log(m+1)\) by the triangle inequalities. The sum of the projective heights of its \(m\) roots, counted with multiplicities, is at most this plus \(\log(m+1)\) by the nonarchimedean Gauss identity and the archimedean Mahler bound by the coefficient sum. One root has at most the average height. The chosen tuples are dense on \(Y\) since their projection is dense in dimension \(s-1\) and \(Y\) is irreducible. Compare ordinary and canonical heights. This proves (16), also in the point case \(s=1\).

\subsection{A cut over the field of definition}

Suppose \(V\) is nonpreperiodic of positive dimension \(r\). Then \(r<n\) since the whole product is fixed. Write \(D=D_V\) and \(A(D)=D B_C(D)\) with \(C\) as in Theorem B, enlarged to work for the finitely many subproducts. Some projection onto \(r+1\) coordinates has a nonpreperiodic hypersurface image \(Y\). To prove this, pick \(r\) independent coordinates as in \S{}6.2 and append each other coordinate in turn. If every resulting hypersurface were preperiodic, the iterates of \(V\) would lie in a finite list of intersections of the corresponding cylinders. Over the generic point of the chosen \(r\) coordinates each such intersection is finite, since each iterated hypersurface still dominates them with finite generic fibre. Every iterate of \(V\) dominates them too and must be a component by dimension. This would give only finitely many iterates. For the selected \(Y\) the field degree is at most \(b_V\), and \(\deg_L Y\le\delta\) since the projection is generically finite on \(V\) and the pullback uses only some of the coordinates.

Apply (2) to \(Y\) relative to the \emph{full joint field} \(F\) of all \(n\) maps. Indeed filling the omitted coordinates with fixed points in \(F\) preserves the degree, essential minimum and orbit of definition, and projection over \(K\) gives \(b_Y\le b_V\) for this same field. For the induced split map on the subproduct, still denoted \(G\), pass to \(Y'=G^j Y\) with \(M=d^j\) between \(C_0 A(D)\) and \(d C_0 A(D)\), where \(C_0\) is a sufficiently large fixed constant. Then
\[
\mu(Y')=M\mu(Y)\ge c C_0,\qquad
\deg_L Y'\le M^r\delta .
\]
The first equality follows from the height law and finite surjectivity on the image, the degree bound from projection. Points of \(V\) of canonical height at most \(1/M\) project after this iteration to points of ordinary sum height bounded by a fixed constant \(H\) on \(Y'\). Choose \(C_0\) so that (15) and (16) contradict the last lower bound for \(\mu(Y')\) if these points impose all the rank of \(Y'\) at box degree \(2m\), where \(m\) now refers to the equation of \(Y'\). There is therefore a form through these images not vanishing identically on \(Y'\).

The form can be taken over \(F(V)\), because the spaces of equations are invariant under its absolute Galois group. In each space choose the unique reduced echelon basis in a fixed monomial order to see descent. Pull the form back under projection and iteration. We obtain a proper cut on \(V\) of coordinate degrees at most \(2m M\), containing every point of height at most \(c'/A(D)\). By B\'ezout the sum of the degrees of its components is at most
\[
2m M\delta\le 2 M^{r+1}\delta^2. \tag{17}
\]
Indeed intersection with the cutting divisor is dominated in degree by intersection with \(2m M L\) by nefness of the omitted coordinate classes. Every component has dimension \(r-1\) when the cut is nonempty.

\subsection{Induction}

The induction includes maximality and equivariance of the collection under conjugation over \(F\). For a preperiodic \(V\) use \(V\) itself. For a wandering point use (1) with the threshold decreased by a factor two. Otherwise take (17) and its conjugates over \(F\). Decompose their distinct components into orbits, with representatives \(V_i\). Then
\[
\sum_i D_{V_i}\le 2b_V M^{r+1}\delta^2
\le C' D^{r+3} B_{C'}(D).
\]
Apply induction to the representatives and transport the covers to all conjugates. For each orbit retain the covers on those children of the original cut lying inside \(V\). Each conjugate has the same heights and degrees as the representative. The sum of the costs for one orbit is bounded by its orbit size times the bound for the representative. To make this counting precise, perform induction with the strengthened bound
\[
b_V \sum_Y\deg_L Y\le C D_V^{a_r} B_C(D_V) \tag{18}
\]
by counting the covers \emph{with their parent incidences}. In fact for this strengthened bound count the children with multiplicity across parents if a child belongs to more than one conjugate cut. These incidences form invariant collections since each cut is defined over its parent's field. An incidence is an ordered pair of a conjugate parent and a distinct component of its cut, counted once irrespective of scheme multiplicity. If a child occurs \(t_i\) times across these parents, all of its conjugates occur \(t_i\) times and the preceding degree sum holds with \(t_i D_{V_i}\) in place of \(D_{V_i}\). Use the maximal preperiodic subvarieties in each child supplied by induction. These collections are equivariant, so each parent has the same total cost when counted with the child incidences. Thus the cost multiplied by \(b_V\) is at most
\[
\sum_i t_i C D_{V_i}^{a_{r-1}} B_C(D_{V_i}).
\]
Here (18) at the previous stage pays for the orbit size. Since \(a_{r-1}\ge1\), the sum of powers with these multiplicities is at most the power of the sum. Also \(\log(2D_{V_i})\le C''\log(2D)\), so increasing the constants gives (18) with \(a_r=(r+3)a_{r-1}\). The same estimates allow the threshold in (3) to be taken below every child threshold and the cutting threshold. The strengthened start for a preperiodic parent costs \(D_V\), and \(a_0=1\).

This proves the existence of a finite cover by preperiodic subvarieties in \(V\) at the stated cost. Every preperiodic subvariety of \(V\) has dense preperiodic points by Theorem B, all in this cover. By irreducibility it is contained in one member. The maximal members are therefore exactly the maximal irreducible preperiodic subvarieties of \(V\). This proves (3).

\section{The dynamical Mahler integral}

For (19) take any monic \(f\in\mathbb Z[z]\) of degree \(d_0>1\). The reduction hypothesis will enter only when applying Theorem B. Work over \(\mathbb Q\) with all coordinates equal to \(f\). In this section use the polynomial lift \((Y^{d_0} f(X/Y),Y^{d_0})\). Its iterates have good reduction at all finite places. In particular this choice gives the usual maximum metric there. At infinity write
\[
G_f(z)=\lim_{j\to\infty} d_0^{-j}\log^+|f^j(z)|.
\]
The affine frame \(Y\) has log norm \(-G_f(z)\) by the construction in \S{}3. Its curvature measure is the equilibrium probability measure \(\nu_f\), supported on the Julia set where \(G_f=0\). Indeed \(G_f\) is the Green function with pole at infinity of the filled Julia set. It is continuous by the canonical metric limit, is zero on bounded orbits, and is harmonic on the escape locus by locally uniform convergence there of the harmonic functions after escape. At infinity it is \(\log|z|+o(1)\) by monicity and telescoping. These are the Green function characterization and the potential-theoretic description of the equilibrium measure. See M. Baker and R. Rumely \cite[{\S{}\S{}2.1 and 3.5}]{BR06} and Carter--Lal\'{\i}n--Manes--Miller--Mocz \cite[{Propositions 2.1--2.2}]{CLMMM22}.

First let \(P\) be primitive, and multihomogenize to its actual coordinate degrees \(l_i\), obtaining a section of \(M=\sum_i l_i L_i\). Denote the divisor by \(Z\) with multiplicities. We claim
\[
H(Z)=n!\,m_f(P). \tag{19}
\]
The section is given the product canonical metric. The mixed intersection \((\bar L^n\bar M\mid X)\) is zero: pulling all factors back under the diagonal dynamical map scales it by \(d_0^{n+1}\), while the degree of the map is \(d_0^n\). Apply (12). At a finite place the measure for \(\bar L^n\) has mass \(n!\) at the Gauss point of the product chart, from the irreducible special fibre of the standard product model and the Segre degree (Burgos Gil--Philippon--Sombra \cite[{Definition 1.3.15}]{BPS14}). There the section has norm one by primitivity. At infinity the measure is \(n!\nu_f^{\otimes n}\) by expansion, since two curvature forms pulled back from the same projective line have zero product. This follows first for smooth metrics, then by uniform approximation of the canonical metrics and weak convergence of the measures. On the product of the Julia sets the log norm of the section is exactly \(\log |P|\). Integrability is part of the local height theorem in \S{}6.1. This proves (19).

Now impose the reduction hypothesis of Theorem D. Each geometric irreducible component has nonnegative height by (13). A strictly positive contribution requires a nonpreperiodic component \(V\), since preperiodic components have height zero. Its \(b_V\) distinct conjugates over \(F\) occur in \(Z\) and have the same height. Also
\[
D_V\le\deg_L Z=(n-1)!\sum_i l_i\le n!D.
\]
By (13) and (2),
\[
H(Z)\ge b_V H(V)\ge b_V\deg_L(V)\mu(V)
\ge c/B_C(D_V).
\]
Using (19) and changing constants gives (4). For an arbitrary integer polynomial, removing its positive content adds the logarithm of that content back to the integral. Content greater than one therefore gives at least \(\log 2\). This proves Theorem D. In particular in the primitive case zero integral is equivalent here to preperiodicity of every geometric component. The bound for positive integrals still depends on the degree.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}